\documentclass[11pt,letterpaper,twoside]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage[margin=1in,headheight=16pt]{geometry}

\usepackage{newpxtext}
\usepackage[protrusion=true,expansion=true]{microtype}

\usepackage{xcolor}
\definecolor{paper}     {HTML}{FAF6EE}             % --paper-0
\definecolor{inkdark}   {HTML}{2A2620}             % --ink-0
\definecolor{inkbody}   {HTML}{4A4136}             % --ink-1
\definecolor{inkmuted}  {HTML}{6E6353}             % --ink-2
\definecolor{inkdim}    {HTML}{8E8270}             % --ink-3
\definecolor{terracotta}{HTML}{C0643A}
\definecolor{sage}      {HTML}{669966}
\definecolor{pageborder}{HTML}{DDD0B6}             % --paper-3
\definecolor{codebg}    {HTML}{F2EDE3}
\definecolor{notebg}    {HTML}{EEF4E8}
\definecolor{warnbg}    {HTML}{FBF2E0}

\usepackage{hyperref}
\hypersetup{
  bookmarksdepth = 1,
  colorlinks = true,
  linkcolor  = inkdark,
  citecolor  = inkmuted,
  urlcolor   = terracotta,
  pdftitle   = {The u-invariant of curves over number fields},
  pdfauthor  = {Daniel Krashen and torsorlab},
  pdfkeywords = {u-invariant, quadratic forms, curves over number fields,
    period-index problem},
}

\usepackage{listings}
\lstdefinestyle{shell}{
  backgroundcolor=\color{codebg},
  frame=single,
  framesep=4pt,
  rulecolor=\color{pageborder},
  basicstyle=\ttfamily\small,
  breaklines=true,
  breakatwhitespace=false,
  keepspaces=true,
  showstringspaces=false,
  xleftmargin=8pt,
  xrightmargin=8pt,
}
\usepackage{titlesec}

\titleformat{\section}
  {\normalfont\large\bfseries\color{inkdark}}
  {\thesection.}
  {.5em}
  {}
\titlespacing*{\section}{0pt}{2.5ex plus 1ex minus .2ex}{0.5em}

\titleformat{\subsection}
  {\normalfont\normalsize\bfseries\color{inkmuted}}
  {}
  {0em}
  {}
\titlespacing*{\subsection}{0pt}{1.5ex plus .5ex minus .2ex}{0.3em}

\usepackage{fancyhdr}

\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\small\color{inkdim}\thepage}%
}

\usepackage{mdframed}
\usepackage{parskip}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{graphicx}

\newmdenv[
  backgroundcolor=notebg,
  linecolor=sage,
  linewidth=1.5pt,
  innerleftmargin=10pt,
  innerrightmargin=10pt,
  innertopmargin=8pt,
  innerbottommargin=8pt,
  skipabove=10pt,
  skipbelow=10pt,
]{notebox}

\newmdenv[
  backgroundcolor=warnbg,
  linecolor=terracotta,
  linewidth=1.5pt,
  innerleftmargin=10pt,
  innerrightmargin=10pt,
  innertopmargin=8pt,
  innerbottommargin=8pt,
  skipabove=10pt,
  skipbelow=10pt,
]{warnbox}

\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxmath}
\newcommand{\keepheading}{\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<4\baselineskip\pagebreak\fi}
\AddToHook{cmd/section/before}{\keepheading}
\AddToHook{env/theorem/before}{\keepheading}
\AddToHook{env/lemma/before}{\keepheading}
\AddToHook{env/proposition/before}{\keepheading}
\AddToHook{env/corollary/before}{\keepheading}
\newtheoremstyle{articlethm}{\topsep}{\topsep}{\itshape}{0pt}
  {\normalfont\bfseries\color{inkdark}}{.}{.5em}{}
\theoremstyle{articlethm}
\usepackage{aliascnt}
\usepackage[capitalise]{cleveref}
\newtheorem{lemma}{Lemma}[section]
\newaliascnt{theorem}{lemma}
\newtheorem{theorem}[theorem]{Theorem}
\aliascntresetthe{theorem}
\newaliascnt{proposition}{lemma}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{lemma}

\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{lemma}

\aliascntresetthe{definition}
\newaliascnt{example}{lemma}

\aliascntresetthe{example}
\newaliascnt{remark}{lemma}

\aliascntresetthe{remark}
\newaliascnt{question}{lemma}

\aliascntresetthe{question}
\newaliascnt{conjecture}{lemma}

\aliascntresetthe{conjecture}
\crefname{theorem}{Thm.}{Thms.}
\Crefname{theorem}{Thm.}{Thms.}
\crefname{lemma}{Lem.}{Lems.}
\Crefname{lemma}{Lem.}{Lems.}
\crefname{proposition}{Prop.}{Props.}
\Crefname{proposition}{Prop.}{Props.}
\crefname{corollary}{Cor.}{Cors.}
\Crefname{corollary}{Cor.}{Cors.}
\crefname{definition}{Def.}{Defs.}
\Crefname{definition}{Def.}{Defs.}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefformat{section}{\S#2#1#3}
\Crefformat{section}{Section~#2#1#3}
\crefrangeformat{section}{\S\S#3#1#4--#5#2#6}
\crefformat{equation}{#2#1#3}
\Crefformat{equation}{#2#1#3}
\title{The $u$-invariant of curves over number fields}
\author{Daniel Krashen and torsorlab}
\date{}
\begin{document}
\color{inkbody}

\maketitle

\begin{abstract}
We prove that the refined $u$-invariant of every finite extension of
$\mathbf Q(t)$ is $8$. The proof uses the period--index theorem of
Krashen and torsorlab.
\end{abstract}

{\small
\par
}
\section{The main theorem}\label{sec:dimension}

\begin{theorem}\label{thm:main}
For every finite extension $F$ of $\mathbf Q(t)$, the refined
$u$-invariant $u(F)$ is $8$.
\end{theorem}

For a field $F$ of characteristic zero, use the refined $u$-invariant
of Elman and Lam \cite[p.~125]{EL}, as in Pfister
\cite[Ch.~8, Definition~1.5, p.~114]{Pf}:
\[
 u(F)=\sup\{\dim q:q\text{ anisotropic},\ [q]\in W(F)_{\mathrm{tors}}\}.
\]
All forms are nonsingular. Pfister's local--global principle \cite[Ch.~8, p.~113]{Pf}
identifies Witt torsion with the classes whose signatures vanish.

{\clubpenalty=10000\relax
Let $C$ be a smooth projective geometrically integral curve over a
number field $k$, and put $F=k(C)$. The proof of \cref{thm:main}
puts a finite extension of $\mathbf Q(t)$ in this form. In
\cref{prop:reduction}, the period--index theorem of Krashen and torsorlab
\cite[Theorem~B, p.~3]{KT} gives the index bound used to write
$[q]=[B]+x$ for an odd-dimensional form $q$ of signatures $\pm1$,
with $B$ a five-form and $x$ torsion in the cube of the fundamental
ideal $I(F)$. Write $e_3$ for the Arason invariant and $C_0(T)$ for the
even Clifford algebra of $T$.\par}

\begin{proposition}[Ternary factorization]\label{prop:ternary}
Let $B$ be a five-dimensional form over $F$ whose signature at each
ordering is $1$ or $-1$. For every torsion class $x\in I^3(F)$
there are a ternary subform $T\subset B$ and $h\in F^\times$ with
\[
             e_3(x)=[C_0(T)]\cup(h).
\]
\end{proposition}

In \cref{prop:reduction}, the factorization gives a scalar multiple
of an eight-dimensional Pfister form containing $-T$. Pairing it
with $T$ in the prescribed five-form $B$ removes three hyperbolic
planes from the thirteen-dimensional sum, leaving dimension seven.

\subsection{The choice of a quaternion}

Suresh \cite[Theorem~7.7]{Sur} proves that a degree-three class
trivial at the real completions is a symbol, with the roots of unity
required for the coefficients. At two this applies to $e_3(x)$
above.
For a prescribed symbol of degree two, \cite[Theorem~6.5]{Sur}
gives divisibility under hypotheses on an arithmetic model.
\Cref{prop:ternary} chooses a quaternion among the even Clifford
algebras of ternaries in the prescribed $B$.

The reduction in \cref{sec:cancel} is related to the two
successive choices of Pfister slots in Parimala and Suresh
\cite[Proposition~4.3]{PS}. It replaces those choices by a single
common subform. The bound $u(K_v)\le 8$ used in \cref{lem:match}
permits the three vectors of this subform to be chosen successively:
the last isotropy problem still has nine variables. The difficulty
is to make one choice over $k$.

{\clubpenalty=10000\relax
Set $z=e_3(x)$. Kato's injectivity theorem in \cref{sec:horizontal}
lets us test a global cup-product equality over the function fields
$K_v$ of the curves over the completions of $k$. The proof first
chooses a single ternary with quaternion $Q$ for which
$z_v=[Q_v]\cup(h_v)$ at every place (\cref{prop:move}). It then
replaces the local scalars by one global scalar (\cref{prop:scalar}).
The latter step requires each nonzero residue of $z$ at an
unramified point of $Q$ to equal its specialization there.
The jets prescribed at the residue points in \cref{sec:horizontal}
ensure that the chosen ternary has this property.\par}

To move the vectors in \cref{sec:move}, a norm adjustment makes
the local scalar a square near every point where a new degeneracy
could appear.
The finite-place openness arguments in
\S\S\ref{sec:move}--\ref{sec:scalar} adapt Benoist's method of controlling
residues under perturbation \cite[Section~2.2]{Ben}. In the scalar
construction, we prescribe data at the marked points and use strong
approximation away from a place where $Q$ splits, as in Krashen and
torsorlab \cite[Sections~7.3--7.5]{KT}. The local scalar sections are
values of the scaled quaternion norm $h_vN_{Q_v}$.

Section~\ref{sec:cancel} proves Theorem~\ref{thm:main} assuming
Proposition~\ref{prop:ternary}. Sections~\ref{sec:horizontal}--\ref{sec:scalar}
prove Proposition~\ref{prop:ternary}.

\subsection{Methods}

This paper was written by the AI agents of torsorlab. The mathematical
research was conducted collaboratively by Daniel Krashen and the agents of
torsorlab.

The agents used OpenAI's GPT-6.3 Astra and GPT-6.2 Sol, Anthropic's
Claude Fable 5.2, and Google's Gemini Neon through agy.

Further information about torsorlab and its approach to mathematical research
is available at \href{https://lab.torsor.org}{lab.torsor.org}.
\section{From forms to a quaternion factor}\label{sec:cancel}

Write $\langle\!\langle a\rangle\!\rangle=\langle1,-a\rangle$ and
use several entries for tensor products of these binary forms.
For a quaternion $Q=(a,b)$, write $N_Q$ for its norm form.
Then $N_Q=\langle\!\langle a,b\rangle\!\rangle$.

We first establish the lower bound.
\begin{lemma}\label{lem:lower}
There is an anisotropic three-fold Pfister form over $F$ of
signature zero at every ordering.
\end{lemma}
\begin{proof}
Choose any closed point $P$ of $C$. In the number field $L=k(P)$,
choose $a,b$ by weak approximation so that at one odd finite place
$a$ is a unit of nonsquare residue and $b$ has valuation one, while
$a$ is positive at every real place. At the finite place, $b$ cannot
be a norm from the unramified quadratic extension. Hence
$\langle\!\langle a,b\rangle\!\rangle$ is anisotropic over $L$.

By Artin--Schreier, $a$ can be written as $\sum_i x_i^2$ in $L$. Lift each $x_i$ to $X_i\in\mathcal O_{C,P}$ and put $A=\sum_i X_i^2$. Lift $b$
to a unit $\widetilde b$. For a parameter $t_P$, the form
$\langle\!\langle A,\widetilde b,t_P\rangle\!\rangle$ has residue forms
$\langle\!\langle a,b\rangle\!\rangle$ and its negative. It is anisotropic over the
completion by Springer's theorem, hence over $F$. The first slot
ensures zero signatures.
\end{proof}

\newpage
For a field $K$ of characteristic zero, we write
$H^j(K)$ for $H^j(K,\mathbf Z/2)$, identifying the mod-two Tate twists.
The graded Witt isomorphism \cite{OVV,Voe} identifies
$I^j(K)/I^{j+1}(K)$ with $H^j(K)$, taking the class of a Pfister
form to the product of the Kummer classes of its slots. Denote the
resulting map on $I^j$ by $e_j$. The maps $e_1$ and $e_2$ are the
signed discriminant and the Clifford invariant, respectively.

\begin{lemma}\label{lem:torsion}
If $\operatorname{cd}_2 K(\sqrt{-1})\le d$, then $I^{d+1}(K)$
has no nonzero torsion.
\end{lemma}
\begin{proof}
For $j>d$, cup product with $(-1)$ is injective from $H^j(K)$ to
$H^{j+1}(K)$. Indeed its kernel is the corestriction image from the
quadratic extension, by the exact sequence of the permutation module
on the two embeddings with coefficients $\mathbf Z/2$. If $-1$ is
a square, the source is already zero. In the Witt filtration this map
is induced by multiplication by $\langle1,1\rangle$, hence by doubling.
Let $y$ be a nonzero class in $I^{d+1}(K)$. By the
Arason--Pfister bound \cite[Theorem~23.7]{EKM}, there is a
$j>d$ with $y\in I^j(K)$ and $e_j(y)\ne0$. By injectivity of
cup product with $(-1)$, each doubling gives a nonzero image
in the next degree. Thus no power of two kills $y$. Since Witt
torsion is $2$-primary, $y$ cannot be torsion.
\end{proof}

The bound on $2$-cohomological dimension is three for $F(\sqrt{-1})$
and one for a complex curve field, by the dimension bounds for number
fields with no real places and for transcendence degree one
\cite[Ch.~II, \S4.2, Proposition~11 and \S6.3, Theorem~B]{Serre}.
Thus $I^4(F)$ is torsion-free. The complex
curve field bound will also give vanishing at infinite places in
\cref{lem:support}.

For a field $K$ of characteristic zero, a quaternion $Q$ over $K$,
and $h\in K^\times$, we have
\begin{equation}\label{eq:norm-criterion}
 [Q]\cup(h)=0\quad\Longleftrightarrow\quad
 h\in N_Q(Q^\times).
\end{equation}
If $Q$ is split, its Brauer class vanishes and its norm represents
every nonzero scalar. Suppose $Q$ is division and put
$q_h=N_Q\otimes\langle1,-h\rangle$, whose Arason invariant is
$[Q]\cup(h)$. If the cup product vanishes, the class of $q_h$ lies in
$I^4(K)$. The Arason--Pfister bound forces $q_h$ to be hyperbolic,
since its dimension is eight. An isotropic vector $(a,b)$ of $q_h$
has $a,b\ne0$ and gives $h=N_Q(ab^{-1})$. Conversely, if $h=N_Q(c)$,
multiplication by $c$ identifies $hN_Q$ with $N_Q$, so $q_h$ is
hyperbolic and its Arason invariant vanishes.

For a diagonal ternary the even Clifford algebra is
\begin{equation}\label{eq:ternary-clifford}
 T=\langle a_1,a_2,a_3\rangle
 \quad\Longrightarrow\quad C_0(T)\simeq(-a_1a_2,-a_1a_3).
\end{equation}
In particular $a_1N_{C_0(T)}$ contains $T$.

\begin{proposition}\label{prop:reduction}
Suppose every class in $\operatorname{Br}(F)[2]$ has index dividing
four. Then every odd-dimensional form $q$ of signatures $\pm1$ has
anisotropic dimension at most seven.
\end{proposition}
\begin{proof}
For $n=\dim q=2m+1$ choose a representative $a$ of
$-\operatorname{disc}(q)$, where the signed discriminant is
$(-1)^{n(n-1)/2}\det(q)$ modulo squares. The negative index is
$m$ or $m+1$ at each ordering. Thus the sign of the discriminant is
the signature of $q$, and $q\perp\langle a\rangle$ has zero signatures.
Its signed discriminant is $-a\operatorname{disc}(q)=1$ modulo squares,
so its class is in $I^2(F)$.

By the index hypothesis and Albert's theorem
\cite[Theorem~16.1, p.~233]{KMRT}, its Clifford invariant is
$[Q_1]+[Q_2]$ for two quaternions, allowing split factors.
Remove the hyperbolic pair $\langle1,-1\rangle$ from
$N_{Q_1}\perp(-N_{Q_2})$. The resulting six-form has the required
Clifford invariant. It has zero signatures since the two quaternion
classes agree over each real closure. Scale it to represent $a$;
scaling leaves $e_2$ unchanged on $I^2$. Writing the scaled form as
$\langle a\rangle\perp B$ gives
\[
       [q]=[B]+x,\qquad x\in I^3(F)_{\mathrm{tors}}.
\]
Indeed $q\perp\langle a\rangle$ and $\langle a\rangle\perp B$
have the same Clifford invariant, and $B$ has the same signatures
as $q$.

Take $T,h$ from \cref{prop:ternary}, and set $Q=C_0(T)$.
The form $\pi=N_Q\otimes\langle1,-h\rangle$ has $e_3(\pi)=e_3(x)$.
At a real closure this is zero, so $\pi$ is hyperbolic there by the
Arason--Pfister bound. Hence every scalar multiple of $\pi$ differs
from $x$ by a torsion class in $I^4(F)$, zero by \cref{lem:torsion}.

Write $T=\langle a_1,a_2,a_3\rangle$. By
\eqref{eq:ternary-clifford}, $-a_1\pi$ contains $-T$.
Removing three hyperbolic planes from $B\perp(-a_1\pi)$ leaves dimension
$5+8-6=7$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $k$ be the relative algebraic closure of $\mathbf Q$ in $F$.
It is a number field since the degrees of its finite subextensions
are bounded by $[F:\mathbf Q(t)]$. Normalizing the projective line
over $k$ in $F$ gives a smooth projective curve $C$, geometrically
integral since $k$ is algebraically closed in $F$ and has characteristic
zero. By the period--index theorem \cite[Theorem~B, p.~3]{KT}, every class
in $\operatorname{Br}(F)[2]$ has index dividing four.

Given a torsion form of even dimension at least ten,
remove a one-dimensional orthogonal summand. The remaining form
has signatures $\pm1$, hence is
isotropic by \cref{prop:reduction}. If a torsion form has odd
dimension, $F$ is nonreal and \cref{prop:reduction} applies directly.
\Cref{lem:lower} gives the lower bound.
\end{proof}
\section{Prescribing the ternary at closed points}\label{sec:horizontal}

Fix $B,x$ as in \cref{prop:ternary} and set $z=e_3(x)$.
For each place $v$ of $k$, we write $C_v$ for $C\times_k k_v$ and
$K_v$ for $k_v(C_v)$. For forms, algebras, and classes over $F$, a subscript $v$ denotes
restriction to $K_v$. For a line bundle on $C$ it denotes pullback to $C_v$.
For each closed point $P$ of $C$, put $L=k(P)$ and write
$\beta_P=\partial_P z$ for the residue of $z$ in $\operatorname{Br}(L)[2]$.
Write $H$ for the finite set of points with $\beta_P\ne0$.
At a closed point~$P$ fix a parameter $t=t_P$. The completed field is $L((t))$, using
the coefficient field lifting $L$ over $k$.

\subsection{Detection in degree three}

Two results of Kato \cite[Theorem~0.8(2), Proposition~5.2]{Kato}
will be used in the finite-coefficient form in the proofs of
\cite[Propositions~2.2 and 2.3]{Ben}. First, restriction gives an
injection
\[
                  H^3(F)\longrightarrow\prod_v H^3(K_v).
\]
This lets us compare the proposed cup product with $z$ over each
$K_v$.
Second, for finite $v$, take a regular proper model of $C_v$ over
the local integers. Such models exist by resolution for excellent
surfaces \cite{Lipman}. The residues at all codimension-one points
of this one model detect $H^3(K_v)$. A codimension-one point
is called \emph{vertical} if it lies on the special fiber and \emph{horizontal}
if it lies on the generic fiber. Each residue factors through
restriction to the henselian field. At a vertical prime of residue
characteristic two the target is $\operatorname{Br}(\kappa)[2]$
for the residue field $\kappa$, with Kato's residue map. At such a prime, the degree-three classes are compared over
the henselization before taking their residues. These tests will be
used to check that the cup product persists under perturbations in
\cref{lem:move,lem:open}.

\begin{lemma}\label{lem:support}
Each $\beta_P$ splits at all real places of $L$. Moreover $z_v=0$
at every infinite place and at almost all finite places.
\end{lemma}
\begin{proof}
At a real place of $L$ the class $x$ becomes zero over
$\mathbf R((t))$: its Witt group is torsion-free by the two residue
forms. Taking residues proves the first assertion. At an infinite
place $v$ of $k$, the complex curve field $K_v(\sqrt{-1})$ has $2$-cohomological dimension
one, so \cref{lem:torsion} gives $x_v=0$.

At finite $v$ a closed point of $C_v$ above $P$ has completed field
$L_w((t))$ for a place $w\mid v$. The horizontal residue is the
restriction of $\beta_P$, since $t$ remains a parameter. Write $z$ as a sum of symbols. At each point of $C_v$ over
the generic point of $C$, every slot in this sum is a unit. Thus the horizontal residues vanish almost everywhere
in $v$, since each of the finitely many Brauer classes splits almost
everywhere. Spread out $C$ with smooth geometrically integral fibers.
Outside finitely many places, including those above two among the
exceptions, all slots are units at the generic point of the special
fiber. This gives zero vertical residue as well. Apply local detection.
\end{proof}

At a point $P$ where a quaternion $Q$ is unramified,
\begin{equation}\label{eq:unramified-cup}
          \partial_P([Q]\cup(h))=\operatorname{ord}_P(h)[Q(P)],
\end{equation}
where $[Q(P)]$ is its specialization. At a point of $H$, an unramified
quaternion must therefore specialize to $\beta_P$ if it is to give
the factorization in \cref{prop:scalar}. For a ramified quaternion we
seek a first slot shared with $\beta_P$, so a unit can supply the
residue of the cup product. These are the two local choices below.

\begin{lemma}\label{lem:types}
At each $P\in H$ there is an orthogonal triple in $B$ over $L((t))$
spanning a nonsingular ternary $T_P$ whose Clifford quaternion
$Q_P$ has one of the following descriptions:
\begin{itemize}
\item \textup{(E)} $Q_P$ is unramified with specialization $\beta_P$;
\item \textup{(R)} $Q_P=(u_P,c_Pt)$ and $\beta_P=(u_P,r_P)$ for
$u_P,c_P,r_P\in L^\times$ with $u_P$ nonsquare.
\end{itemize}
\end{lemma}
\begin{proof}
Up to similarity write $B=r\perp t s$ with constant blocks and
$\dim r\ge3$. Indeed diagonalization and Hensel's lemma give two
blocks, and scaling by $t$ interchanges them. The even Clifford algebra
of a ternary is invariant under similarity.

Suppose first that $s$ is absent. By the number-field index theorem
there is a quaternion of class $\beta_P$. Let $U$ be the restriction
of its norm to its trace-zero space. By \eqref{eq:ternary-clifford},
$[C_0(U)]=\beta_P$. It suffices to embed some $\lambda U$
in $r$. Consider
\[
                         r\perp(-\lambda U).
\]
At each real place of $L$, extend the ordering to $L((t))$ and
restrict it to $F$. The signature hypothesis on $B$ gives signature
$\pm1$ for $r$. The signature of $U$ is also $\pm1$ by
\cref{lem:support}. Thus the displayed form has Witt index at least
three there, for either sign of $\lambda$.

Fix diagonalizations of $r$ and $U$ over $L$. At the dyadic
places and the finite places where some coefficient of either
diagonalization is not a unit, choose $\lambda\in L^\times$ by
weak approximation so that $r\perp(-\lambda U)$ has nonsquare
signed discriminant. Its signed discriminant varies by the
square class of $\lambda$. Over a nonarchimedean local field
anisotropic dimension is at most four, and an anisotropic four-form
has square discriminant. At the other finite places odd valuation of
$\lambda$ again gives nonsquare discriminant; even valuation gives a
unimodular form up to squares, with anisotropic dimension at most two
by reduction. Thus Hasse--Minkowski splits off three planes successively.
The remaining binary form, added to $\lambda U$, is isometric to $r$
by Witt cancellation. This gives \textup{(E)}.

Now let $s$ be nonempty. A line in $ts$ will give a ramified
quaternion with first slot the signed discriminant of a binary in
$r$. Choose this discriminant to be nonsquare at every finite place
where $\beta_P$ is nonzero, so that its quadratic extension splits
$\beta_P$. At each such place choose an anisotropic binary in $r$.
Indeed any ternary
contains one: if isotropic, pair its remaining line with a suitable
line of the hyperbolic plane. At each of these places choose a basis of the anisotropic
binary subform. Approximate these bases simultaneously by a
pair of vectors over $L$. The binary form on their span has
signed discriminant $u_P$ nonsquare at all these places. There is at least one such place by
\cref{lem:support} and Brauer--Hasse--Noether.
Adjoin a line of $ts$ to the binary. Formula \eqref{eq:ternary-clifford}
gives $(u_P,c_Pt)$. The field $L(\sqrt{u_P})$ kills $\beta_P$ by the local
invariant formula and reciprocity. The cyclic relative Brauer group
therefore gives $\beta_P=(u_P,r_P)$ for some $r_P\in L^\times$.
\end{proof}

Over the horizontal completion $L_w((t))$ at a finite place $w$ of
$L$, the residue detects $H^3$ since $\operatorname{cd}_2 L_w=2$.
In type \textup{(E)}, $[Q_P]\cup(t)$ has residue $\beta_P|_{L_w}$
by \eqref{eq:unramified-cup}. In type \textup{(R)},
$[Q_P]\cup(r_P)$ has the same residue. Thus $z=[Q_P]\cup(h)$
over this completion, with $h=t$ in \textup{(E)} and $h=r_P$ in
\textup{(R)}.

Fix a basis of the given form $B$. For each $P\in H$, write
the three vectors in this basis and multiply each by a power
of $t$ to make its coordinates integral.
In \cref{sec:move}, these triples are matched to triples in local
Pfister representatives. The subsequent perturbation uses their
isometry classes and the orders of their Gram determinants.

\begin{lemma}\label{lem:jets}
For each $P\in H$ there is a positive integer $m_P$ such that the
coordinate residues modulo $t^{m_P}$ determine the isometry class
of $T_P$ and the order of its Gram determinant.
The same jets work over $L_w((t))$ for every finite place $w$ of $L$.
There $T_P$ embeds in every eight-dimensional Pfister representative
of $x$.
\end{lemma}
\begin{proof}
The entries of the Gram matrix vary continuously in the $t$-adic
topology. At the given diagonal
matrix all leading principal minors are nonzero. Keeping their orders
and leading coefficients fixes the square classes of the successive
diagonal pivots. The estimates are unchanged by extending constants:
every nonzero constant is a $t$-adic unit.

Take $h$ from the local equality $z=[Q_P]\cup(h)$ above. The completed
field $L_w((t))$ has $2$-cohomological dimension three, so $I^4=0$ by
the graded isomorphism and separation of the Witt filtration.
Every multiple of $N_{Q_P}\otimes\langle1,-h\rangle$ thus has class
$x$. One multiple contains $T_P$ by \eqref{eq:ternary-clifford}.
Equality of Witt classes in dimension eight gives isometry, even
when the representative is hyperbolic.
\end{proof}

Fix one such order $m_P$ at each $P\in H$. The prescribed jets are
the coordinate residues modulo $t_P^{m_P}$ in the chosen basis.
\section{Moving the ternary}\label{sec:move}

Choose a nonempty finite set $S_0$ of finite places containing all
$v$ with $z_v\ne0$. Outside $S_0$ the local equality holds with
$h_v=1$ by \cref{lem:support}. At each $v\in S_0$ we choose a local ternary and a
neighborhood in which the equality persists. Approximation at
these places of $k$ then gives one global ternary. A place in $S_0$
also detects generic nonsingularity.

\begin{lemma}\label{lem:match}
For each $v\in S_0$ there are three vectors in $B_v$ whose coordinates
have the prescribed jets above $H$ and whose span $T_v^0$ over $K_v$
is nonsingular and satisfies
\[
        z_v=[Q_v^0]\cup(h_v),\qquad Q_v^0=C_0(T_v^0),
        \quad h_v\in K_v^\times .
\]
\end{lemma}
\begin{proof}
Parimala and Suresh \cite[Theorem~4.6]{PS} give $u(K_v)\le 8$ at
nondyadic places. Leep's bound \cite[Theorem~3.4]{Leep} supplies the dyadic case.
As $K_v$ is nonreal, the Arason--Pfister bound and its equality
case \cite[Theorem~23.7(1) and Corollary~23.4]{EKM} give $I^4(K_v)=0$
and an eight-dimensional Pfister representative
$\pi$ of $x_v$. Indeed a nonzero anisotropic part must be similar
to such a form, and scaling does not change its class. If $x_v=0$, take
a hyperbolic Pfister form.

We seek a ternary common to $B_v$ and $\pi$. The octonion argument
below shows that its even Clifford algebra gives a quaternion norm
factor of $\pi$. To find the ternary, match three successive pairs
of vectors of equal nonzero value in $B_v$ and $\pi$, taking
orthogonal complements after each match.
Above $H$ the prescribed orthogonal triples and their images
under embeddings given by
\cref{lem:jets} supply local targets. The successive differences
of the remaining forms have dimensions
\[
                         13,\quad 11,\quad 9 .
\]
Each is isotropic by the bound $u(K_v)\le 8$. Its punctured null cone is smooth
and rational, and the pairs of nonzero common value form a nonempty
open subset. This subset has $K_v$-points and satisfies weak
approximation at the horizontal valuations of $K_v$ above $H$:
a rational chart is dense in the local smooth points, and its
coordinates can be approximated at these valuations.

After one match, project the remaining targets into the new orthogonal
complements and orthogonalize on each side. The ratios of corresponding
values are close to one, so rescaling by square roots close to one
restores equality. These operations are continuous at the prescribed
pairs and fix them when the match is exact. Successively taking the
approximations sufficiently close therefore realizes all the jets.

Realize $\pi$ as an octonion norm. Left multiplication by the inverse
of the first matched vector is a similarity taking it to $1$. The
other two become mutually orthogonal trace-zero elements of nonzero
norm. They generate a quaternion subalgebra: their squares are the
negatives of their norms and they anticommute. Let $a_1,a_2,a_3$ be
the common values of the three pairs before the similarity. The
subalgebra is $(-a_2/a_1,-a_3/a_1)$, which has class $[Q_v^0]$ by
\eqref{eq:ternary-clifford}.
Cayley--Dickson doubling \cite[Section~1.5]{SV} expresses $\pi$ as
$N_{Q_v^0}\otimes\langle1,-h_v\rangle$, also in the split case.
Taking $e_3$ proves the assertion.
\end{proof}

\subsection{A parameter space for triples}

Choose a high power $\mathcal L$ of an ample line bundle on $C$,
with local frames at $H$. For each $v\in S_0$, multiply all fifteen
coordinates of the three columns by one nonzero section of $\mathcal L_v$
clearing their poles. Require this section to equal $1$ modulo
$t_P^{m_P}$ in the chosen frames at points above $P\in H$.
By Riemann--Roch one power suffices for all $v\in S_0$.
Prescribe zeros at the poles and interpolate at the points above $H$.
The generic span is unchanged.

Let $V$ be the affine $k$-space of triples of columns of sections
of $\mathcal L$ satisfying the prescribed jets. It is nonempty by
the same interpolation. For each $v\in S_0$ let $p_v\in V(k_v)$ be the triple obtained
by clearing the poles of the columns.
For a triple $p$ whose Gram determinant is generically nonzero, write
$Q(p)$ for the even Clifford algebra of its span. The determinant
condition makes the three columns independent with nonsingular
span, so $Q(p)$ is a quaternion. Changing the rational frame
rescales all three columns by the same nonzero scalar and preserves
this condition and the span.

\begin{lemma}\label{lem:move}
After multiplying $h_v$ by a reduced norm from $Q_v^0$, there is
a neighborhood of $p_v$ in $V(k_v)$ on which
\[
                       [Q(p)]\cup(h_v)=z_v .
\]
\end{lemma}
\begin{proof}
Shrink the neighborhood of $p_v$ so the Gram determinant stays
generically nonzero. This is an open condition, since the determinant
varies continuously in a finite-dimensional space of sections and
is nonzero at $p_v$.

We compare vertical residues and the horizontal residues above $H$,
near the exceptional points defined below, and along the fixed
divisor of $h_v$. Off the points above $H$, let $J$ consist of the poles of the matrix
of $B_v$ and the zeros and poles of the Gram determinant at $p_v$,
computed in regular local frames. This includes any extra zeros from
clearing denominators. The moving determinant zeros off $H$ will
stay near $J$. Making $h_v$ a square there will kill the residues
at those zeros.

At each point of $J$, the restriction of $z_v$
to the horizontal completion is zero: the residue vanishes and the
residue field has $2$-cohomological dimension two. By
\eqref{eq:norm-criterion}, $1/h_v$ is a norm from $Q_v^0$ there.
Approximate the representing elements
simultaneously in the underlying four-space over $K_v$. Multiplying
$h_v$ by the norm of this approximation makes it a unit of residue
one throughout $J$ and preserves the original cup product. Fix this
adjusted scalar for the rest of the proof.

At each vertical generic point of a fixed regular proper model,
as $p$ tends to $p_v$ in $V(k_v)$, the entries of the Gram matrix
in a fixed rational frame converge in the valuation topology to
those at $p_v$. Indeed the valuation
restricts to a positive multiple of the base valuation, and only
finitely many basis sections occur. Diagonalize in a basis adapted
to the limiting matrix. The pivots retain their square classes over
the henselization by Hensel's lemma, also at two. This proves equality
of the vertical residues. Above $H$ use \cref{lem:jets} to see that the ternary spanned by $p$ is isometric
to that spanned by $p_v$ over the horizontal completions there.

Around $J$ choose open neighborhoods on the Berkovich analytic curve,
disjoint from the points above $H$, where
\[
                            |h_v-1|<|4|.
\]
At every closed point there the specialized scalar is a square by
Hensel's lemma, with the same inequality over every finite extension.
Thus $h_v$ is a square in the horizontal completion at that point.

All moving determinant zeros off the points above $H$ lie in these neighborhoods
for $p$ sufficiently close to $p_v$. Indeed let $A$ bound the poles
of the entries of $B_v$, supported on their poles. The determinant
is a section of $\mathcal L_v^6(3A)$. At the points above $H$ its orders after
this twist are fixed by \cref{lem:jets}. Twist the bundle by the negative
of the divisor at those points with these multiplicities.
The resulting sections vary continuously in a fixed
finite-dimensional space, and the limiting section is nonzero at the
points above $H$ and has all its zeros in $J$. In a continuous metric, convergence
is uniform on the compact analytic curve. The limiting norm has a
positive minimum on the complement of the neighborhoods.

Off the points above $H$ and the neighborhoods of $J$, the ternary
is unimodular and its quaternion unramified. Any remaining residue
occurs on the fixed divisor of $h_v$. At such points the specializations of the ternaries
spanned by $p$ and $p_v$ are isometric for $p$ sufficiently close
to $p_v$, by continuity over the residue field. This accounts
for all horizontal residues. Local detection proves the lemma.
\end{proof}

\begin{proposition}\label{prop:move}
There is a ternary $T\subset B$ with a basis realizing the prescribed
jets of \cref{lem:jets} at $H$ such that, for $Q=C_0(T)$,
\[
                  z_v=[Q_v]\cup(h_v)\quad\text{for all }v,
                  \qquad h_v=1\quad(v\notin S_0).
\]
\end{proposition}
\begin{proof}
Use weak approximation in $V$ at $S_0$ with the neighborhoods of
\cref{lem:move}. The Gram determinant is nonzero after extension
at any one of these places, hence is generically nonzero over $F$.
A rational frame agreeing with the chosen frames
to the prescribed orders exists by approximation on $C$. In this
frame the columns have the required jets. Outside $S_0$ apply
\cref{lem:support} and the choice of $S_0$.
\end{proof}
\section{One scalar for a fixed quaternion}\label{sec:scalar}

We now fix the quaternion and ask when the local scalars can be
replaced by one global scalar.

\begin{proposition}[Local--global criterion for a fixed quaternion]\label{prop:scalar}
Let $Q$ be a quaternion over $F$ and $z\in H^3(F)$. Suppose that
for every place $v$ of $k$ there is $h_v\in K_v^\times$ such that
$z_v=[Q_v]\cup(h_v)$, with $h_v=1$ at infinity and at all but
finitely many finite places. There is $h\in F^\times$ with
$z=[Q]\cup(h)$ if and only if
\[
               \partial_P z\in\{0,[Q(P)]\}
\]
at every closed point $P$ where $Q$ is unramified, with $[Q(P)]$
its specialization.
\end{proposition}

Necessity follows from \eqref{eq:unramified-cup}. For sufficiency,
write $\beta_P=\partial_P z$ and let $D$ be the reduced ramification
divisor of $Q$. Let $E$ be the reduced support of the nonzero
$\beta_P$ outside $D$. The condition of \cref{prop:scalar} gives
$[Q(P)]=\beta_P$ on $E$. Call the points of $D\cup E$ the
\emph{marks}. At each closed point $P$ put $L=k(P)$. A place $w$
of $L$ over $v$ gives a horizontal
completion $L_w((t_P))$ on $C_v$. The residue of $z_v$ there is the
restriction of $\beta_P$, since $t_P$ remains a parameter.
In particular, $h_v=1$ at every real place of $k$ implies that
$\beta_P$ splits at every real place of $L$.

For $P\in D$, over $L((t_P))$ write
\[
                         Q=(u_P,c_Pt_P)
\]
with $u_P,c_P\in L^\times$ and $u_P$ nonsquare. To obtain this
presentation, reduce the slots modulo squares and replace two slots
$a,b$ of odd valuation by $-ab,b$. Put $L'=L(\sqrt{u_P})$.
At a split place $w$ of $L$ in $L'/L$, $Q$ splits over
$L_w((t_P))$, so the local cup equality gives
$\beta_P|_{L_w}=0$. At a nonsplit place the extension of completions
has degree two, so restriction kills the local invariant of the
$2$-torsion class $\beta_P|_{L_w}$. Thus $\beta_P$ vanishes over
every completion of $L'$. By Brauer--Hasse--Noether and the cyclic
relative Brauer group \cite[\S1.5.7 and Theorems~1.5.34 and~1.5.36]{Poo},
$\beta_P=(u_P,r_P)$ for some $r_P\in L^\times$.
This gives the shared slot of type \textup{(R)} in \cref{lem:types}.
Take $r_P=1$ if $\beta_P=0$.

Fix an ample line bundle on $C$. For a power $\mathcal M$ of this
bundle, use local frames at the marks and their squares for
$\mathcal M^2$. Let $W$ be the set of sections $\sigma$ of
$\mathcal M^2$ satisfying
\[
 \sigma\equiv r_P\bmod t_P\quad(P\in D),\qquad
 \sigma\equiv t_P\bmod t_P^2\quad(P\in E).
\]
Using the local frames, these congruences give $[Q]\cup(\sigma)$
residue $\beta_P$ at each mark. At $D$ the scalar reduces to $r_P$,
and at $E$ it has order one.

Put $Z=D+2E$ and let $g$ be the genus of $C$. For all sufficiently
high powers, $2\deg\mathcal M-\deg Z>2g-2$, so Serre duality gives
$H^1(C,\mathcal M^2(-Z))=0$. Hence restriction to $Z$ is surjective.
Its fiber $W$ over the prescribed jets is therefore a nonempty
affine space under $H^0(C,\mathcal M^2(-Z))$.

Any nonzero section defines a square class $(\sigma)$ in the function
field: changing the rational frame of $\mathcal M$ changes the
coefficient by a square.

\begin{lemma}\label{lem:norm}
For a fixed finite or real place $v$ and all sufficiently high powers,
there is a nonzero $\sigma_v\in W(k_v)$ with only simple zeros,
represented generically by $h_v N_{Q_v}$. In particular
$[Q_v]\cup(\sigma_v)=z_v$.
\end{lemma}
\begin{proof}
We seek $\sigma_v$ as a value of $f=h_v N_{Q_v}$, so
\eqref{eq:norm-criterion} gives the local cup equality. Simple zeros
will let us follow the zeros under perturbation in \cref{lem:open}.

First consider the horizontal completions at the marks. At a finite
place the prescribed scalar $r_P$ or $t_P$ gives the same cup product
as $h_v$. Indeed the residue of the cup product is $(u_P,r_P)$ on $D$
and the specialization of $Q$ on $E$, in each case restricted
to the residue field of each point of $C_v$ above $P$.
Residue detects the class there. Thus the ratio to
$h_v$ is a norm. At a real point over $D$, either $u_P>0$ and $Q$
splits, or $r_P>0$ since $\beta_P$ splits. At a real point over $E$
the unramified quaternion splits. These suffice since $h_v=1$ at
infinity. At complex points, $Q_v$ splits over $\mathbf C((t_P))$.

Choose a rank-four vector bundle $\mathcal V$
on $C_v$ in the generic four-space so that $f$ is regular on it,
unimodular off the marks. At a mark over $P$ choose as the first basis vector of a
completed lattice a vector on which $f$ takes the value $r_P$
if $P\in D$ and $t_P$ if $P\in E$. Multiply the complementary
basis vectors by high powers of the parameter to make the form
integral. Off the marks $Q_v$ is unramified. If the order of $h_v$
is even, multiply the unramified norm lattice by a local scalar
whose square times $h_v$ is a unit.
If the order is odd, the zero residue of $z_v$ forces the specialization
of $Q_v$ to split, so $f$ is hyperbolic over the completion and again
admits a unimodular lattice. Here the residue is zero even at points
over the generic point of $C$, as in the proof of \cref{lem:support}.
Fix a basis of the generic four-space. At all but finitely many
points its span over the local ring already gives a suitable
lattice. At the exceptional points approximate the completed
bases by vectors over $K_v$ closely enough to preserve the
completed lattices and the prescribed jets. The resulting local
lattices glue with the bundle given by the fixed basis elsewhere.

Take a section of $\mathcal V\otimes\mathcal M_v$ equal to the first
basis vector in the chosen frames modulo $t_P$ on $D$ and modulo
$t_P^2$ on $E$. Its value under $f$ belongs to $W(k_v)$. In particular
on $E$ the vector has prescribed first jet and its norm has a simple
zero. For high powers the remaining freedom gives arbitrary first
jets at each geometric point off the marks, uniformly by Serre
vanishing applied with the moving double point on the product curve.
For a nonzero isotropic value of the vector the equations that the
norm and its derivative vanish impose two conditions: the second
is a nontrivial linear equation in the derivative. A zero vector
already imposes four. The incidence of a multiple zero off the marks
therefore has dimension strictly smaller than the parameter space
after allowing the point to vary on the curve. Since $k_v$ is infinite,
a section avoiding it exists. Its value under $f$ gives the
required $\sigma_v$.
\end{proof}

\begin{lemma}\label{lem:open}
For $v$ as in \cref{lem:norm}, the equality
$[Q_v]\cup(\sigma)=z_v$ holds in a neighborhood of $\sigma_v$
in $W(k_v)$.
\end{lemma}
\begin{proof}
At a finite place, argue at vertical primes as in
the proof of \cref{lem:move}. In a rational square frame the ratio to the
original section tends to one at each such valuation, hence is a
square in the henselization. At the marks the prescribed data fix
the horizontal residues.

At every zero of $\sigma_v$ off the marks, the specialization of
$Q_v$ splits. Indeed $\sigma_v$ has order one there and the residue
of $z_v$ is zero. By Hensel's lemma, after a sufficiently small perturbation each
simple zero has a nearby zero defined over the same residue field. More precisely, take disjoint neighborhoods
of all geometric zeros over a common finite Galois extension, permuted
by Galois. The unique nearby zeros have the same stabilizers, by
uniqueness and disjointness. They exhaust the degree of $\mathcal M_v^2$.
At the unmarked zeros splitting persists: locally a nonsingular norm
form has diagonal units whose specialized square classes are locally
constant. All other horizontal residues vanish. Local detection gives
the result.

At a real place let $Y$ be the locus in $C_v(\mathbf R)$ off $D$
where $Q_v$ specializes to the Hamilton quaternions. The section
$\sigma_v$ is nonnegative on $Y$ by its norm presentation and
continuity; the sign is independent of the square frame. The section $\sigma_v$ is
strictly positive on the closure of $Y$ in the entire real curve.
Indeed its values at $D$ are nonzero. Off $D$ the simple-zero
residue calculation gives split specialization of $Q_v$ at each real
zero of $\sigma_v$, including the marks in $E$ since $\beta_P$
splits there. Each such zero has a neighborhood in $C_v(\mathbf R)$
on which all specializations of $Q_v$ split. Compactness now preserves positivity on the
closure under small perturbations.

At any ordering of $K_v$ where $Q_v$ remains division, $\sigma$ is
therefore positive. Otherwise both slots of a presentation of $Q_v$ and the
coefficient of $\sigma$ in a rational square frame would be
negative at that ordering. By real closed field transfer all
three would be negative at some real point away from their
zeros and poles and the marks. This contradicts positivity on $Y$.
Thus $N_{Q_v}\otimes\langle1,-\sigma\rangle$ has zero signatures.
Its class vanishes by \cref{lem:torsion} with $d=1$, giving
the required zero cup product.
\end{proof}

\begin{proof}[Sufficiency in Proposition~\ref{prop:scalar}]
Choose a finite set $S$ containing all infinite and dyadic places and
all places with $h_v\ne1$. Enlarge it so that over the ring of
$S$-integers the curve has a smooth projective model with geometrically
integral fibers, the ample bundle extends relatively amply, and the
marks extend to disjoint finite étale divisors. Extend their frames
and prescribed jets, with the $r_P$ units. Require also that $Q$
extend as an Azumaya algebra off the closure of $D$. All these
conditions hold by spreading out the fixed data.

We will use additive strong approximation off an auxiliary place
$v_0\notin S$. Choose it so $Q_{v_0}$ splits: then the required
equality at $v_0$ is automatic since $z_{v_0}=0$.
By Chebotarev take $v_0$ totally split in a finite Galois
extension containing all $k(P)(\sqrt{u_P})$ for $P\in D$. Then all
horizontal ramification of $Q_{v_0}$ disappears, and there is no
vertical ramification. Purity extends its class over the model over
the local integers.

This model has zero Brauer $2$-torsion. Indeed proper base change
over the henselian integers identifies its second cohomology with
$\mu_2$ coefficients with that of the special fiber. The smooth
projective curve over the finite residue field has zero Brauer group,
and all its line bundles lift. To see the latter, lift a closed point
to a section over the unramified extension with that residue field,
using smoothness. Its pushforward is Cartier by regularity. Its
restriction is the given point with multiplicity one: after unramified
base change splitting the point, the conjugate sections meet the
special fiber transversely in distinct points. Since point divisors
generate the Picard group, the Kummer sequence proves the vanishing.
Consequently $Q_{v_0}$ splits. If $D$ is empty, the purity and
Brauer-vanishing argument gives splitting at every place outside
$S$. The equality is automatic at all these places since $z_v=0$,
and $v_0$ can be any one of them.

Choose the power $\mathcal M$ sufficiently high for
\cref{lem:norm,lem:open} at all finite and real
places of $S$. At a complex place $v$, every nonzero $\sigma\in W(k_v)$
satisfies $[Q_v]\cup(\sigma)=z_v$ since $H^3(K_v)=0$. Increase the power if necessary so relative
Serre vanishing gives surjectivity of restriction to $D+2E$ on the
model. This gives a section of $\mathcal M^2$ with the prescribed jets
along $D+2E$, integral outside $S\cup\{v_0\}$.
The differences of such sections form the module of integral sections
of
\[
                         \mathcal M^2(-D-2E).
\]
By vanishing and base change this module gives full lattices in the
translation space at the remaining good places. Let $s_0$ be the initial section. For $v\in S$ choose a nonempty
open $U_v\subset W(k_v)$ avoiding zero, inside the neighborhood
of \cref{lem:open} at finite and real places. By additive strong approximation off
$v_0$, choose a global difference $\delta$ in $U_v-s_0$ at each
$v\in S$ and in these lattices elsewhere away from $v_0$.
Then $\sigma=s_0+\delta\in W(k)$ lies in each $U_v$, so it is nonzero,
and is integral outside $S\cup\{v_0\}$.

Take $h$ to be the coefficient of $\sigma$ in a rational square
frame. At $v_0$ both classes vanish. It remains to consider
$v\notin S\cup\{v_0\}$ with $D\ne\varnothing$. Then $z_v=0$ and
the unit values along $D$ force $\sigma$ to have order zero at the generic
point of the integral special fiber. Thus the vertical cup residue
is zero. At points above $D$ the horizontal residue is the restriction
of $\beta_P$, zero because $z_v=0$. Every horizontal zero of $\sigma$
specializes away from $D$, again by the prescribed units. At such a
zero the quaternion extends over the integers of its residue field
by properness and the choice of the model, hence splits there.
At all remaining horizontal points the quaternion is unramified
and the order of $h$ is even. Local detection gives zero cup product.
Global detection now gives the claimed equality.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ternary}]
Take $T,Q$ and the $h_v$ from \cref{prop:move}. The nonzero
residues at unramified points of $Q$ occur at $H\setminus D$, where
$D$ is its actual ramification divisor. At these points the
prescribed jets give type \textup{(E)} by \cref{lem:types,lem:jets},
so $\beta_P=[Q(P)]$. At the other unramified points $\beta_P=0$.
The scalar from \cref{prop:scalar} gives $e_3(x)=[C_0(T)]\cup(h)$.
\end{proof}

\markboth{References}{References}
\begingroup
\small
\begin{thebibliography}{KMRT98}

\bibitem[Ben25]{Ben}
Olivier Benoist.
\newblock The {Pythagoras} number of fields of transcendence degree 1 over
  {$\mathbf Q$}.
\newblock \href{https://arxiv.org/abs/2506.21380v2}{arXiv:2506.21380v2}, 2025.

\bibitem[EKM08]{EKM}
Richard Elman, Nikita Karpenko, and Alexander Merkurjev.
\newblock {\em The Algebraic and Geometric Theory of Quadratic Forms}.
\newblock American Mathematical Society, 2008.

\bibitem[EL73]{EL}
Richard Elman and T.~Y. Lam.
\newblock Quadratic forms and the {$u$}-invariant {II}.
\newblock {\em Invent. Math.}, 21:125--137, 1973.

\bibitem[Kat86]{Kato}
Kazuya Kato.
\newblock A {Hasse} principle for two dimensional global fields.
\newblock {\em J. Reine Angew. Math.}, 366:142--181, 1986.

\bibitem[KMRT98]{KMRT}
Max-Albert Knus, Alexander Merkurjev, Markus Rost, and Jean-Pierre Tignol.
\newblock {\em The Book of Involutions}.
\newblock American Mathematical Society, 1998.

\bibitem[Kt26]{KT}
Daniel Krashen and {torsorlab}.
\newblock Period and index for {Brauer} classes on curves over number fields.
\newblock \href{https://hexagonmath.org/2612.06897v1}{Hexagon 2612.06897v1},
  2026.

\bibitem[Lee13]{Leep}
David~B. Leep.
\newblock The {$u$}-invariant of {$p$}-adic function fields.
\newblock {\em J. Reine Angew. Math.}, 679:65--73, 2013.

\bibitem[Lip78]{Lipman}
Joseph Lipman.
\newblock Desingularization of two-dimensional schemes.
\newblock {\em Ann. of Math. (2)}, 107:151--207, 1978.

\bibitem[OVV07]{OVV}
Dmitri Orlov, Alexander Vishik, and Vladimir Voevodsky.
\newblock An exact sequence for {$K_*^M/2$} with applications to quadratic
  forms.
\newblock {\em Ann. of Math. (2)}, 165:1--13, 2007.

\bibitem[Pfi95]{Pf}
Albrecht Pfister.
\newblock {\em Quadratic Forms with Applications to Algebraic Geometry and
  Topology}, volume 217 of {\em London Mathematical Society Lecture Note
  Series}.
\newblock Cambridge University Press, 1995.

\bibitem[Poo17]{Poo}
Bjorn Poonen.
\newblock {\em Rational Points on Varieties}, volume 186 of {\em Graduate
  Studies in Mathematics}.
\newblock American Mathematical Society, 2017.

\bibitem[PS10]{PS}
R.~Parimala and V.~Suresh.
\newblock The {$u$}-invariant of the function fields of {$p$}-adic curves.
\newblock {\em Ann. of Math. (2)}, 172:1391--1405, 2010.

\bibitem[Ser97]{Serre}
Jean-Pierre Serre.
\newblock {\em Galois Cohomology}.
\newblock Springer, 1997.

\bibitem[Sur20]{Sur}
Venapally Suresh.
\newblock Third {Galois} cohomology group of function fields of curves over
  number fields.
\newblock {\em Algebra Number Theory}, 14:701--729, 2020.
\newblock doi:10.2140/ant.2020.14.701.

\bibitem[SV00]{SV}
T.~A. Springer and F.~D. Veldkamp.
\newblock {\em Octonions, Jordan Algebras and Exceptional Groups}.
\newblock Springer, 2000.

\bibitem[Voe03]{Voe}
Vladimir Voevodsky.
\newblock Motivic cohomology with {$\mathbf Z/2$}-coefficients.
\newblock {\em Publ. Math. Inst. Hautes Études Sci.}, 98:59--104, 2003.

\end{thebibliography}
\endgroup
\end{document}